\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{{\mathbb R}}

\newcommand{\C}{{\mathbb C}}
\newcommand{\F}{{\mathcal F}}

\DeclareMathOperator{\Tr}{Tr}
\numberwithin{equation}{section}
\hypersetup{pdftitle={The completely bounded Hausdorff--Young constant},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries
The completely bounded Hausdorff--Young constant\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
We answer a question of Pisier by proving that the completely
bounded Hausdorff--Young constant on $\R^d$ equals one for
$1\le p\le2$. For $1<p<2$ the scalar constant is strictly smaller,
and already two-by-two matrices give a strict increase.
The norm stays strictly below one at every fixed finite matrix
size for these exponents. At size $N^d$ it is at least
$\cos^{2d}(\pi/(2N+2))$.
The complete norm equals one on every locally compact group,
even when the input is restricted to a fixed measurable set of
positive finite measure. The result extends to twisted regular
representations and in particular to the Weyl transform.
The tests are finite-dimensional compressions of translations.
On a group, pairing two such compressions on vectors concentrated
near the diagonal cancels the multiplier and recovers a Haar
measure average.

\section{The complete norm of the Fourier transform}

For a linear map $T$ between operator spaces define
\[
 \|T\|_n=\|\operatorname{id}_{M_n}\otimes T:
                   M_n(E)\longrightarrow M_n(F)\|,\qquad
 \|T\|_{\rm cb}=\sup_{n\ge1}\|T\|_n,\qquad T:E\to F .
\]
Throughout the paper $1\le p\le2$ and $1/p+1/q=1$.
On $\R^d$ write $H_{p,n}(\R^d)$ for the $n$th matrix norm
of $\F:L^p\to L^q$ with the natural operator space structures,
and $H_{p,\mathrm{cb}}(\R^d)$ for the supremum.
The Babenko--Beckner theorem \cite{Babenko,Beckner} gives
\[
          H_{p,1}(\R^d)=B_p^d,\qquad
          B_p=(p^{1/p}/q^{1/q})^{1/2}
\]
with the endpoint interpreted by continuity.

In 2002 Pisier asked Parcet whether the completely bounded norm
also equals $B_p^d$. Cowling, Martini, M\"uller and Parcet
\cite[Remark 5.5]{CMMP} recorded the question and posed its
global and local versions for groups.

\begin{theorem}\label{thm:main}
For all integers $d,N\ge1$ and every $1\le p\le2$,
\[
             H_{p,\mathrm{cb}}(\R^d)=1,\qquad
             H_{p,N^d}(\R^d)\ge
                 \cos^{2d}\!\left(\frac{\pi}{2(N+1)}\right).
\]
For $1<p<2$ and $n\ge2$ one has
\[
    B_p^d<H_{p,2}(\R^d)\le H_{p,n}(\R^d)
          \le 1-\sin(2\pi/q)\exp(-C_d n^2)
\]
for a finite constant $C_d$ depending only on $d$. Also
$H_{p,n}(\R^d)\le n^{2/p-1} B_p^d$.
\end{theorem}

To see what changes at matrix levels, take a cube of volume one.
Each translation compressed to the cube has norm at most one.
More importantly, averaging these compressions against an
arbitrary matrix-valued contraction still gives a contraction.
The averaging operator has a kernel bounded by one on the
product of two unit cubes. These two bounds are precisely the
two input endpoint estimates for the natural matrix norms.
After Fourier transformation the compressions become rank-one
matrices sampled from the continuous family of characters.
The resulting lower bound tends to one. Section~\ref{sec:cube}
gives two quantitative versions. The proof for matrices of size
two in Section~\ref{sec:two} uses a fourth-order perturbation of
a matrix Gaussian. For example $H_{4/3,2}(\R)>(421/400)B_{4/3}$.
Matrix norms are nondecreasing by adjoining zero rows and columns.
For the strict upper bound at finite levels, Section~\ref{sec:finite}
uses two averages along an interpolation strip to reduce the
problem to a scalar uncertainty principle.

On a locally compact group $G$ we write $\F_{\sigma,p}$ for
the Fourier transform associated to a normalized continuous
unitary multiplier $\sigma$, with the twisted left regular
representation at $p=1$ and Plancherel coordinates at $p=2$.
Section~\ref{sec:group} specifies the interpolation spaces,
including the conventions for nonunimodular groups. For
$\sigma=1$ this is the group transform in \cite[Section 2]{CMMP}.

\begin{theorem}\label{thm:group}
Let $G$ be a locally compact group and $\sigma$ a normalized
continuous unitary multiplier. If $G$ is second countable,
$\sigma$ may also be jointly Borel measurable.
For every measurable $E\subset G$ with $L^p(E)\ne\{0\}$,
\[
      \|\F_{\sigma,p}:L^p(E)\longrightarrow
                                FL_\sigma^q(G)\|_{\rm cb}=1 .
\]
Moreover, with $M_u f=uf$, the map
\[
   u\longmapsto\F_{\sigma,p}M_u:\quad
   L^\infty(G)\longrightarrow
                 \operatorname{CB}(L^p(G), FL_\sigma^q(G))
\]
is a complete isometry.
\end{theorem}

Here the $k$th matrix space of $\operatorname{CB}(E,F)$ is
$\operatorname{CB}(E,M_k(F))$. In particular the local complete
constant, obtained by restricting inputs to arbitrarily small
identity neighbourhoods, is one. On a second countable real Lie
group of dimension $d\ge1$, Wang \cite{Wang} obtains $B_p^d$
for the scalar local constant, strictly smaller for $1<p<2$.
For the Weyl transform and quantum Euclidean spaces, Qiu and
Xiong \cite{QX} obtain the scalar Euclidean constant. The
group theorem yields complete norm one for these transforms
as shown in Section~\ref{sec:weyl}.

\section{Compressed translations on a cube}\label{sec:cube}

We first give a direct proof on $\R^d$. We use
$\widehat f(\xi)=\int f(x)e^{-2\pi i x\cdot \xi}\,dx$ and
$q=p/(p-1)$, with $q=\infty$ at $p=1$. We write $M_n(E)$
for the $n$th matrix space of an operator space $E$.
The natural matrix norms on commutative $L^s$ spaces are as follows.
At $s=\infty$ one uses the essential supremum of the matrix operator
norm. At $s=1$ one uses the predual structure, so
\begin{equation}\label{eq:matrixL1}
 \|F\|_{M_n(L^1)}
  =\sup_{m\ge1}\ \sup_{\|U\|_{M_m(L^\infty)}\le1}
      \left\|\int U(x)\otimes F(x)\,dx\right\|_{\rm op}.
\end{equation}
For $1<s<\infty$ one interpolates these two matrix spaces at $1/s$,
starting at $\infty$. In particular $L^2$ is the operator Hilbert
space $OH$ \cite{Pisier}. A Hilbert space isometry between two
such spaces is a complete isometry.

At $p=1$ the Fourier transform is a complete contraction by
\eqref{eq:matrixL1}, taking $U$ to be a scalar character.
At $p=2$ this follows from Plancherel. Complex interpolation gives
the upper bound one at every intermediate order.

\begin{proposition}\label{prop:cube}
For every integer $N\ge2$ and $n=N^d$ there is a nonzero
$F_N\in M_n(C_c(\R^d))$, supported on $[-1,1]^d$, such that
simultaneously for $1\le p\le2$,
\begin{equation}\label{eq:euclideangap}
 \|F_N\|_{M_n(L^p)}\le1,\qquad
 \|\widehat F_N\|_{M_n(L^q)}\ge \beta_N^d,
\end{equation}
where, writing $H_j=\sum_{k=1}^j 1/k$ and denoting Euler's constant
by $\gamma$,
\begin{equation}\label{eq:exactbeta}
 \beta_N=1-\frac2{\pi^2}
       \left(\sum_{k=N}^\infty \frac1{k^2}+\frac{H_{N-1}}N\right)
 =1-\frac{2(\log N+1+\gamma)}{\pi^2N}+O(N^{-3}).
\end{equation}
For each $p$ the same bounds are possible with support
in any prescribed neighbourhood of the origin.
\end{proposition}
\begin{proof}
Let $Q=[0,1]^d$, $I_N=\{0,\ldots,N-1\}^d$ and
$e_\eta(s)=\mathbf1_Q(s)e^{2\pi i \eta\cdot s}$.
Let $V:\C^n\to L^2(\R^d)$ be the isometry with columns
$e_k$, $k\in I_N$. Write $T_x f(s)=f(s-x)$ and put
\[
                  F_N(x)=V^* T_x V .
\]
The support follows from $Q-Q=[-1,1]^d$, and continuity from
strong continuity of translation. The matrix $L^\infty$ bound
is immediate. For the matrix $L^1$ bound, the integral in
\eqref{eq:matrixL1} is a compression of the operator on
$L^2(Q;\C^m)$ with kernel $U(s-t)$. Its norm is at most one
by Cauchy--Schwarz, since $|Q|=1$. Interpolation proves the
first inequality of \eqref{eq:euclideangap}.

By the change of variables $t=s-x$,
\[
 H_N(\xi):=\widehat F_N(\xi)=v_\xi v_\xi^*,\qquad
 v_\xi=V^*e_{-\xi}.
\]
Thus $\|H_N(\xi)\|_{\rm op}=\Tr H_N(\xi)=:w_N(\xi)\le1$
and $\int w_N=n$ by Plancherel. On $M_n(L^s)$ consider
\[
               \ell_N(X)=\frac1n\int \Tr[H_N(\xi)^*X(\xi)]\,d\xi .
\]
This functional has norm at most one for $s=\infty$. For $s=1$
apply \eqref{eq:matrixL1} with $U=\overline{H_N}$, conjugating
entries individually, and evaluate on the unit vector
$n^{-1/2}\sum_{j=1}^n e_j^{\,0}\otimes e_j^{\,0}$, where the
$e_j^{\,0}$ are the standard coordinate vectors. This gives the
same bound. Interpolation now yields
\begin{equation}\label{eq:cubeestimate}
 \|\widehat F_N\|_{M_n(L^q)}\ge\ell_N(H_N)=
                  \frac1n\int w_N(\xi)^2\,d\xi .
\end{equation}

Set $\operatorname{sinc}(t)=\sin(\pi t)/(\pi t)$, with value
one at zero. Then $w_N(-\xi)=\prod_{j=1}^d u_N(\xi_j)$ with
$u_N(t)=\sum_{k=0}^{N-1}\operatorname{sinc}^2(t-k)$.
By Plancherel the overlap of two translates of
$\operatorname{sinc}^2$ separated by $k\in\mathbb Z$ equals
\[
 \int_{-1}^1(1-|s|)^2 e^{2\pi i k s}\,ds
    =\begin{cases}2/3 & k=0,\\
              1/(\pi^2 k^2)& k\ne0 .
      \end{cases}
\]
Consequently
\[
 \frac1N\int_{\R}u_N^2
    =\frac23+\frac2{\pi^2}\sum_{k=1}^{N-1}\frac{1-k/N}{k^2}
    =\beta_N .
\]
The expansion in \eqref{eq:exactbeta} follows by Euler--Maclaurin,
as the terms of order $N^{-2}$ cancel. Thus the right side of
\eqref{eq:cubeestimate} equals $\beta_N^d$.
Finally, for support in a smaller cube
use $h^{-d/p}F_N(x/h)$ with $h>0$. The normalized dilations on
both sides are complete isometries by the endpoint formulas
and interpolation, applying the inverse dilation as well.
\end{proof}

\subsection{A matrix bound with quadratic decay}\label{sec:smooth}

A smoother spatial weight improves the rate. We put different
weights on the input and on the test for its Fourier transform.

\begin{proposition}\label{prop:rate}
For $1\le p\le2$, at level $n=N^d$ the matrix norm of the
Euclidean Fourier transform is at least
\[
                  \cos^{2d}\left(\frac{\pi}{2(N+1)}\right).
\]
The same bound holds for tests supported in any ball about zero.
\end{proposition}
\begin{proof}
First let $d=1$. Set $I=[-1/2,1/2]$ and
$u(s)=\sqrt2\cos(\pi s)\mathbf1_I(s)$, so $\|u\|_2=1$.
For $0\le\Re z\le1$ use
\[
   A_z(x)=M_{u^z}T_x M_{u^z},
\]
where $M_v$ means multiplication by $v$, and the powers vanish
off the open interval. For any isometry $V:\C^N\to L^2(I)$ write
$B_z=V^* A_z V$. For real $0\le\theta\le1$,
\begin{equation}\label{eq:win}
           \|B_\theta\|_{M_N(L^{1/\theta})}\le1.
\end{equation}
At $\Re z=0$ use the operator norm. At $\Re z=1$ use
\eqref{eq:matrixL1} with scalar kernel majorant $u(s)u(t)$, of
operator norm one. Interpolation gives \eqref{eq:win}.

We also have the testing inequality
\begin{equation}\label{eq:wout}
       \left\|\int \overline{\widehat B_\theta(\xi)}
                           \otimes X(\xi)\,d\xi\right\|_{\rm op}
                \le\|X\|_{M_N(L^{1/\theta})}.
\end{equation}
Indeed interpolate with the analytic kernel
$\overline{\widehat B_{\bar z}}$. On $\Re z=1$ its pointwise
norm is at most one by the matrix $L^1$ estimate above.
On $\Re z=0$ the uncompressed frequency kernel of
$\widehat A_{\bar z}(\xi)$ is
\[
               u(s)^{\bar z}e^{-2\pi i\xi(s-t)}u(t)^{\bar z}.
\]
The two families of vectors in this rank-one kernel, after
compression and conjugation, are Parseval frames by Plancherel,
since $|u^{\bar z}|=1$ on $I$. The integral in \eqref{eq:wout}
is therefore a compression between two isometries of the
multiplication operator with symbol $X$. This gives the bound
on $M_N(L^\infty)$. For both interpolations one may first use
$u+\varepsilon$ on $I$, normalized in $L^2(I)$ and zero outside,
so that the logarithm on $I$ is bounded, and pass to the limit.
For \eqref{eq:wout} it suffices to start with compactly supported
simple $X$, and the endpoint formulas apply directly.

Take one isometry $V$ for the input at $\theta=1/p$ and another
isometry $W$ for the test at $\theta=1/q$. By
\eqref{eq:win}, \eqref{eq:wout} and Plancherel, the matrix norm
is at least the norm of the compression of
\[
            \int A_{1/p}(x)\otimes\overline{A_{1/q}(x)}\,dx
\]
to $V\C^N\otimes\overline{W\C^N}$. We choose the two ranges to
contain the factors of the vector
\[
 \psi(s,t)=u(s)^{1/p}u(t)^{1/q} D(s-t),\qquad
 D(z)=\sum_{k=0}^{N-1} d_k e^{2\pi i k z},\qquad
 d_k=\sqrt{\frac2{N+1}}\sin\frac{(k+1)\pi}{N+1}.
\]
There are at most $N$ terms, so these choices are possible.
Putting
\[
                  c(z)=\int u(s)^{2/p}u(s-z)^{2/q}\,ds ,
\]
we obtain the following Rayleigh quotient by $z=s-t$:
\begin{equation}\label{eq:ratio}
                \frac{\int_{\R} c(z)^2 |D(z)|^2\,dz}
                     {\int_{\R} c(z) |D(z)|^2\,dz}.
\end{equation}
In the numerator the simultaneous shift leaves $z$ fixed and
integration in $x$ gives the second factor $c(z)$.

The periodization $\sum_{j\in\mathbb Z}c(z+j)$ is at most one
by H\"older on the unit circle, since the supports of integer
translates of $u$ are disjoint up to endpoints. The denominator
of \eqref{eq:ratio} is thus at most $\int_I|D|^2=1$.
For $z\in I$, replace $s$ by $z-s$ in the formula for $c$ and
average the two integrands. Evenness and the arithmetic--geometric
mean inequality give
\[
 c(z)\ge\int u(s)u(s-z)\,ds
       =(1-|z|)\cos(\pi z)+\pi^{-1}\sin(\pi|z|)
       \ge\cos(\pi z).
\]
The last step follows by differentiating $\sin t-t\cos t$.
The numerator is therefore at least
\[
   \int_I\cos^2(\pi z)|D(z)|^2\,dz
      =\frac{1+\sum_{k=0}^{N-2}d_k d_{k+1}}2
      =\cos^2\left(\frac{\pi}{2(N+1)}\right),
\]
using $d_{k-1}+d_{k+1}=2\cos(\pi/(N+1))d_k$ with
$d_{-1}=d_N=0$.

In dimension $d$ use products of the windows, isometries and
test vectors. The endpoint bounds still have constant one and
the Rayleigh quotient is the $d$th power of \eqref{eq:ratio}.
Finally apply the normalized dilations of
Proposition~\ref{prop:cube}.
\end{proof}

\section{Local compression for a twisted regular representation}\label{sec:group}

Let $G$ be a locally compact group with left Haar measure $\mu$.
We use Haar measure on its usual localizable completion, with
essential suprema understood locally. Write $dx=d\mu(x)$ and
$w(t)=\Delta(t)^{-1}$, so $d(t^{-1})=w(t)\,dt$.
Let $\sigma:G\times G\to\mathbb T$ be a continuous normalized
multiplier. When $G$ is second countable we also allow a jointly
Borel measurable multiplier. Thus $\sigma(e,x)=\sigma(x,e)=1$ and
\[
     \sigma(x,y)\sigma(xy,z)=\sigma(x,yz)\sigma(y,z).
\]
On $L^2(G)$ put
\[
 (\lambda_\sigma(x)g)(s)=\sigma(x,x^{-1}s)g(x^{-1}s),
 \qquad
 \lambda_\sigma(f)=\int f(x)\lambda_\sigma(x)\,dx\quad(f\in L^1).
\]
The ordinary left regular representation corresponds to $\sigma=1$.

\subsection{The operator space of Fourier transforms}

Let $M_\sigma$ be the von Neumann algebra generated by the
$\lambda_\sigma(x)$. For $2\le q\le\infty$ we use the matrix norms
\begin{equation}\label{eq:FL}
       FL_\sigma^q(G)=[M_\sigma,OH(L^2(G))]_{2/q}.
\end{equation}
We take the indicated endpoint spaces for $q=\infty,2$.
Compatibility is by left convolution. Namely, both endpoints
act from compactly supported $L^2$ vectors into $L^2(G)$.
For $f\in L^2(G)$ the action on $g$ is
\begin{equation}\label{eq:kernel}
 s\longmapsto\int f(st^{-1})\sigma(st^{-1},t)g(t)w(t)\,dt .
\end{equation}
Its $L^2$ norm is at most
$\|f\|_2\int |g(t)|w(t)^{1/2}\,dt$ by Minkowski's inequality.
This realization is injective. The kernel on any product of
compact sets is square integrable. If the action is zero, test on
$KQ\times Q$ with $K,Q$ compact and $\mu(Q)>0$.
The kernel there vanishes, hence $f=0$ almost everywhere on $K$
by $s=xt$ for $t\in Q$. Formula \eqref{eq:kernel} agrees with
the integrated representation on $L^1\cap L^2$.

For the ordinary group this is the Fourier--Lebesgue space of
\cite[Section 2]{CMMP}, with the natural operator space structure.
Indeed, in left convolution coordinates the Plancherel identification
of $FL^2$ is $f\mapsto f$. The operator $L^2$ space is $OH$.
In the terminology of \cite[Sections 3.3 and 4.1, pp.~809, 815]{Daws}, the
left space is the one with Izumi parameter $-1/2$, with the
opposite predual in the interpolation couple when the von Neumann
algebra has its given matrix norms. Reiteration between this
midpoint and the algebra gives \eqref{eq:FL}. Thus at $q\ge2$
one can specify all the norms required here without choosing
matrix coordinates for $FL^1$. In the Hilsum realization the
ordinary transform is $L_f\Delta^{1/q}$ \cite[(2.6)]{CMMP}.
The interpolation in \eqref{eq:FL} incorporates this modular factor.

The Fourier transform $\F_{\sigma,p}$ is the interpolation of
$f\mapsto\lambda_\sigma(f)$ on $L^1$ with the identity on
$L^2$ in these coordinates. It is a complete contraction.
For the first endpoint, compress the unitaries
$\lambda_\sigma(x)$ to finite-dimensional subspaces and apply
\eqref{eq:matrixL1}. The second endpoint is a complete isometry.
For $a\in G$ the map
\[
       f(s)\longmapsto\sigma(a,a^{-1}s) f(a^{-1}s)
\]
is a complete isometry on $L^p$, by the endpoint formulas and
interpolation. On the Fourier side this map is left multiplication
by $\lambda_\sigma(a)$ on $M_\sigma$ and a unitary on $L^2$.
It follows that the completely bounded norm on tests supported
in $E$ is unchanged on replacing $E$ by $a^{-1}E$.

\subsection{A lower bound in terms of set intersections}

Fix a compact $Q\subset G$ of measure $m>0$, and put
\begin{equation}\label{eq:cQ}
        c_Q=\left(m\int_Q w(t)^2\,dt\right)^{1/2},
   \qquad b_Q(x)=\mu(Q\cap xQ).
\end{equation}
For a measurable set $E$, let $C_{\sigma,p}(E)$ denote the
completely bounded norm of the Fourier transform restricted to
$L^p(E)$, with functions extended by zero. The extension is
completely isometric by the endpoint formulas and restriction.

\begin{proposition}\label{prop:lowergroup}
For every such $E,Q$ and $1\le p\le2$,
\begin{equation}\label{eq:intersect}
        C_{\sigma,p}(E)\ \ge\ \frac{1}{m c_Q}\int_E b_Q(x)\,dx .
\end{equation}
\end{proposition}
\begin{proof}
Let $V:\C^n\to L^2(Q)$ be any isometry, interpreting the range
as vectors on $G$ by extension by zero. Put
\[
       B(x)=V^*\lambda_\sigma(x)V,\qquad F(x)=\overline{B(x)}.
\]
Both have matrix $L^\infty$ norm at most one. Their matrix $L^1$
norms are at most $c_Q$. Indeed the amplification in
\eqref{eq:matrixL1} for $B$ is a compression of the operator
on $L^2(Q;\C^k)$ with kernel
\[
                    U(st^{-1})\sigma(st^{-1},t) w(t)
\]
for a $k$-by-$k$ contraction $U$. Its operator norm is bounded
by the Hilbert--Schmidt norm of the scalar majorant $w(t)$ on
$Q\times Q$, which is $c_Q$. Entrywise conjugation preserves
\eqref{eq:matrixL1}. All these estimates hold after restriction
to $E$. Consequently
\begin{equation}\label{eq:testin}
                 \|\mathbf1_E F\|_{M_n(L^p)}\le c_Q^{1/p}.
\end{equation}

On the range of the transform test by the compression
$X\mapsto V^*XV$, of complete norm at most one on $M_\sigma$.
On the $L^2$ endpoint its amplification acts, up to tensor order,
by
\[
                   X\longmapsto\int B(x)\otimes X(x)\,dx .
\]
The formulas agree by \eqref{eq:kernel}. The last map has
operator norm at most one on $M_k(L^1)$ and at most $c_Q$ on
$M_k(L^\infty)$, by \eqref{eq:matrixL1} applied respectively
to $X$ and $B$. Hence it has norm at most $c_Q^{1/2}$ on
$M_k(L^2)$, independently of $k$. Interpolating on
\eqref{eq:FL} gives the bound $c_Q^{1/q}$.
Applying this test at level $n$ to the transform of
$\mathbf1_E F$ gives
\begin{equation}\label{eq:tensorlower}
 c_Q C_{\sigma,p}(E)
       \ge\left\|\int_E B(x)\otimes\overline{B(x)}\,dx\right\|_{\rm op}.
\end{equation}

Take the supremum over $V$. The matrices on the right compress
the operator
\[
       A_E=\int_{E\cap QQ^{-1}}
               \lambda_\sigma(x)\otimes\overline{\lambda_\sigma(x)}\,dx
\]
to subspaces $V\C^n\otimes\overline{V\C^n}$, using the conjugate
Hilbert space in the second factor. Their union is dense in
$L^2(Q\times Q)$ by approximation by finite sums of simple tensors.
It therefore suffices to test the quadratic form of $A_E$ on
vectors in $L^2(Q\times Q)$.

Take a unit $L^2$ function $h$ supported in a small neighbourhood
of the identity and set
\[
            u_h(s,t)=\mathbf1_Q(s)\mathbf1_Q(t)h(s^{-1}t).
\]
As the neighbourhood shrinks, $\|u_h\|_2^2\to m$.
Indeed $t=sv$ gives a weighted average, with density $|h(v)|^2$,
of $\mu(Q\cap Qv^{-1})$. For $x\in QQ^{-1}$ the matrix
coefficient on $u_h$ of the tensor of translations equals
\begin{align*}
 \int |h(v)|^2\int
   &\mathbf1_{Q\cap xQ}(s)\,\mathbf1_{Q\cap xQ}(sv)\\[-2pt]
   &{}\cdot\sigma(x,x^{-1}s)
              \overline{\sigma(x,x^{-1}sv)}\,ds\,dv .
\end{align*}
Here $(x^{-1}s)^{-1}(x^{-1}t)=s^{-1}t$.
To pass to the limit, set
\[
   k(x,s)=\mathbf1_{Q\cap xQ}(s)\sigma(x,x^{-1}s).
\]
This belongs to $L^2(QQ^{-1}\times G)$. Replacing $k(x,sv)$ by
$k(x,s)$ in the inner integral costs at most
$\|k\|_2\|k(\cdot,\cdot\,v)-k\|_2$ after integration in $x$
over $E\cap QQ^{-1}$. The error tends to zero by strong continuity
of right translation, leaving the integral of $b_Q$ over $E$.
Dividing the quadratic form by $\|u_h\|_2^2$ and taking the limit
in \eqref{eq:tensorlower} proves \eqref{eq:intersect}.
\end{proof}

\subsection{Arbitrary measurable support and matrix multipliers}

\begin{proof}[Proof of Theorem~\ref{thm:group}]
It suffices to consider $0<\mu(E)<\infty$, by passing to a
finite-measure subset if necessary. Fubini gives
\[
               \int_G b_Q(x)\,dx=m\mu(Q^{-1}),
 \qquad
 \frac{\mu(Q^{-1})}{c_Q}
   =\frac{\int_Q w}{(m\int_Q w^2)^{1/2}}\longrightarrow1
\]
as compact neighbourhoods $Q$ shrink to the identity.
For a given $\varepsilon>0$, choose $Q$ small enough that
\[
       \int_E \mathbf1_{G\setminus E}(ax)\,da
               \le\varepsilon\mu(E)\qquad(x\in QQ^{-1})
\]
by continuity of right translation. Averaging with weight $b_Q(x)$
gives some $a\in E$ for which
$\int_{a^{-1}E} b_Q\ge (1-\varepsilon)m\mu(Q^{-1})$.
Translation invariance of the restricted norm and
Proposition~\ref{prop:lowergroup} give the asserted norm one.
All integrations involving $E$ can be performed on countable
unions of compact sets up to null sets, by Haar regularity
for finite-measure sets.

Now let $U\in M_k(L^\infty(G))$ act by $f\mapsto Uf$.
The resulting map $L^p\to M_k(L^p)$ has complete norm at most
$\|U\|_\infty$. At $\infty$ this is the matrix tensor product
bound, and at $1$ it follows by absorbing $U$ into the testing
matrix in \eqref{eq:matrixL1}. Interpolation gives the intermediate
orders. Composing with the Fourier transform proves the upper bound.

For a scalar multiplier $u$, choose $0<c<\|u\|_\infty$ and restrict
to $E=\{|u|>c\}$. Multiplication by $\mathbf1_E/u$, set equal to zero
off $E$, has complete norm at most $1/c$. The result on $E$ therefore
gives $\|\F_{\sigma,p} M_u\|_{\rm cb}\ge c$. For a matrix $U$,
compress the output between two constant unit vectors to obtain the
scalar multiplier $\eta^*U\xi$. A countable dense choice of these
vectors recovers the essential supremum of $\|U(x)\|_{\rm op}$.
\end{proof}

\section{Weyl transforms and quantum Euclidean spaces}\label{sec:weyl}

For $z=(u,v)\in\R^{2m}$ use the Weyl unitaries
\[
          W(z)g(s)=e^{2\pi i v\cdot s+\pi i u\cdot v}g(s+u),
  \qquad \rho(f)=\int_{\R^{2m}} f(z)W(z)\,dz .
\]
This is the normalization of \cite[Section 5]{CMMP}.
The multiplier in $W(z)W(z')=\sigma(z,z')W(z+z')$ is
$\sigma(z,z')=\exp(\pi i(u\cdot v'-u'\cdot v))$.

\begin{corollary}\label{cor:weyl}
The map $\rho:L^p(\R^{2m})\to S^q(L^2(\R^m))$ has completely
bounded norm one. The support restriction and complete isometry
for multipliers in Theorem~\ref{thm:group} hold for $\rho$.
\end{corollary}
\begin{proof}
The integral kernel of $\rho(f)$ is
\[
         (s,t)\longmapsto \int f(t-s,v)e^{\pi i v\cdot(s+t)}\,dv .
\]
Partial Plancherel and the variables $t-s,(s+t)/2$ show that
$\rho$ is unitary from $L^2(\R^{2m})$ onto the Hilbert--Schmidt
space. It intertwines $\lambda_\sigma(z)$ with left multiplication
by $W(z)$, by the multiplier identity. These left multiplications
generate the full algebra of left multipliers by bounded operators.
Indeed the integrals of $W$ against $L^1\cap L^2$ functions are dense
in the Hilbert--Schmidt class in its own norm, and that class
contains every finite-rank operator.

Thus the endpoints in \eqref{eq:FL} identify completely
isometrically with $\mathcal B(L^2(\R^m))$ and $OH(S^2)$, with
their usual compatibility. For the latter assertion, convolution
by $f\in L^2$ on compactly supported $L^2$ vectors corresponds
to left multiplication by $\rho(f)$, first for $f\in L^1\cap L^2$
and then by \eqref{eq:kernel} and approximation. Interpolation
gives the natural $S^q$ matrix norms \cite{Pisier}.
\end{proof}

More generally, for any real skew-symmetric matrix $\Theta$ use
$\sigma(x,y)=\exp(i\langle x,\Theta y\rangle/2)$ on $\R^d$.
These are the quantum Euclidean spaces in \cite{QX}, including
degenerate $\Theta$. With the canonical trace normalized by
$\tau(\lambda_\sigma(f))=f(0)$ on Schwartz kernels, twisted
convolution gives
\[
             \tau(\lambda_\sigma(f)^*\lambda_\sigma(f))=\|f\|_2^2.
\]
The Plancherel representation of this trace identifies
$L^2(M_\sigma,\tau)$ with the regular $L^2(\R^d)$
\cite[Section 2]{QX}. As above, the left action on compactly
supported $L^2$ vectors is precisely \eqref{eq:kernel},
so \eqref{eq:FL} gives the natural $L^q(M_\sigma,\tau)$.
The complete norm is again one, whereas the scalar constant
in \cite[Theorem 1.1]{QX} is $B_p^d$.

\section{Strict increase at the second matrix level}\label{sec:two}

In the proof on a cube the matrix size tends to infinity.
We now show that the scalar optimum already fails for two-by-two
matrices. Write $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
Throughout this section $1<p<2$, $q=p/(p-1)$ and
$r=q/(q-2)$, so $1/p=1/q+1/r$.

\begin{proposition}\label{prop:two}
For small real $a,b$ set
\begin{align*}
 F_{a,b}(x)&=e^{-x^2/2}
      \begin{pmatrix}e^{iax}&b\\ b&e^{-iax}\end{pmatrix},\\
 D_{a,b}&=\alpha_b I+e^{-a^2/(2p)}\delta_b J,\qquad
 \alpha_b=\frac{(1+b)^p+(1-b)^p}2,\quad
 \delta_b=\frac{(1+b)^p-(1-b)^p}2,\\
 Z_{a,b}&=D_{a,b}^{-1/(2p)} F_{a,b}D_{a,b}^{-1/(2p)} .
\end{align*}
Then
\begin{equation}\label{eq:two}
 \liminf_{t\to0}\frac1{t^4}
  \left(\frac{\|\widehat Z_{t,t}\|_{M_2(L^q(\R))}}
        {B_p\|Z_{t,t}\|_{M_2(L^p(\R))}}-1\right)
     \ge \frac{2-p}{3}.
\end{equation}
Consequently for every $d\ge1$ the second matrix norm exceeds
$B_p^d$, even with support in an arbitrarily small ball.
\end{proposition}

\subsection{Factoring the two matrix norms}

Write $S_s^n$ for $n$-by-$n$ matrices with Schatten $s$-norm,
using the ordinary trace. For an operator space $E$ use the
vector-valued Schatten norm of Pisier,
\begin{equation}\label{eq:pisier}
 \|F\|_{S_s^n[E]}
   =\inf_{F=A X B}\|A\|_{2s}\|X\|_{M_n(E)}\|B\|_{2s}
      \qquad(1\le s<\infty).
\end{equation}
Here $A,B$ are constant $n$-by-$n$ matrices.
We also use the Fubini identity $S_s^n[L^s]=L^s(S_s^n)$ and
the matrix norm formula
\begin{equation}\label{eq:matrixsup}
 \|X\|_{M_n(E)}
    =\sup_{\|A\|_{2s},\|B\|_{2s}\le1}\|A X B\|_{S_s^n[E]}.
\end{equation}
See \cite{PisierV} and \cite[Section 4]{BG}. For the commutative
Fubini identity one can
start with finite step functions, using the diagonal subspace of
a Schatten class and the completely contractive diagonal
projection, and then take limits.

We give the short deduction of \eqref{eq:matrixsup} from
\eqref{eq:pisier}. The upper bound for the supremum is immediate.
Represent $E$ completely isometrically on a Hilbert space and
test $X$ between unit vectors in the $n$-fold Hilbert direct sum.
By changing the two matrix bases independently, the vectors have
components $a_i u_i$ and $b_j v_j$ with orthonormal systems
$(u_i),(v_j)$ and nonnegative unit $\ell^2$ vectors $a,b$
(enlarge the space if necessary). Take
$A=\operatorname{diag}(a_i^{1/s})$, $B=\operatorname{diag}(b_j^{1/s})$
and write $A X B=C Y D$.
With $Q=\operatorname{diag}(a_i^{1/s'})$ and
$R=\operatorname{diag}(b_j^{1/s'})$, where $1/s+1/s'=1$,
the absolute value of the tested coefficient is bounded by
\[
 \|QC\|_2\,\|Y\|_{M_n(E)}\,\|DR\|_2
 \le\|C\|_{2s}\,\|Y\|_{M_n(E)}\,\|D\|_{2s}.
\]
Indeed the norms of $(QC)^*(u_i)_i$ and $DR(v_j)_j$ are the
indicated Hilbert--Schmidt norms by orthonormality, and the last
step is H\"older. Taking the infimum proves the formula. For
$E=L^s$ the inner norm is $\|A X B\|_{L^s(S_s^n)}$ by Fubini.

For $F=F_{a,b}$ take minimizing factors in \eqref{eq:pisier}
at $s=p$, $E=L^p$. They may be taken positive by polar
decomposition, with $\|A\|_{2p}=\|B\|_{2p}=1$. Indeed, normalized
outside factors form a compact set, and on a minimizing sequence
with bounded $\|X\|_{M_2(E)}$ the limiting factors are invertible.
A left or right null vector would annihilate $F$ almost everywhere
on the corresponding side. Since $F$ is invertible pointwise,
we can pass to the limit in $X=A^{-1}F B^{-1}$ and obtain
attainment by continuity.

At these factors
\[
      \|A X B\|_{L^p(S_p^2)}=\|A\|_{2p}\|X\|_{M_2(L^p)}\|B\|_{2p}.
\]
Replacing $A$ by $e^{tH}A$, $H=H^*$, gives an inequality with
the left side at most the right side. Differentiating logarithms
at zero and varying $H$ gives
\[
 A^{2p}=\frac{\int |F(x)^*|^p\,dx}{\|F\|_{L^p(S_p^2)}^p},\qquad
 B^{2p}=\frac{\int |F(x)|^p\,dx}{\|F\|_{L^p(S_p^2)}^p},
\]
where one uses a right multiplication for the second formula.
To evaluate the two integrals, factor the matrix in $F$ as
$U(I+bJ)U$ with $U=\operatorname{diag}(e^{iax/2},e^{-iax/2})$.
Gaussian integration gives $D_{a,b}\int e^{-p x^2/2}\,dx$ for
each numerator.
Thus $X$ is a scalar multiple of $Z_{a,b}$. Applying
\eqref{eq:pisier} to $\widehat F=A\widehat X B$ yields
\begin{equation}\label{eq:bridge}
 \frac{\|\widehat Z_{a,b}\|_{M_2(L^q)}}{\|Z_{a,b}\|_{M_2(L^p)}}
    \ge \frac{\|\widehat F\|_{S_p^2[L^q]}}{\|F\|_{L^p(S_p^2)}}.
\end{equation}

For the numerator on the right we have
\begin{equation}\label{eq:cross}
 \|Y\|_{S_p^n[L^q]}
     =\inf_{Y=A X B}\|A\|_{2r}\|X\|_{L^q(S_q^n)}\|B\|_{2r}.
\end{equation}
Indeed factor $X$ by \eqref{eq:pisier} at order $q$ and use
Schatten H\"older for both outside factors. Conversely each positive
outside factor $C$ at order $p$ in \eqref{eq:pisier} splits as
$C^{p/r} C^{p/q}$, giving the reverse bound.

\subsection{The minimizing factors for the output}

Put $g(x)=e^{-x^2/2}$. In the frequency coordinate $\xi$ scaled
so the transform is evaluated at $\xi/(2\pi)$,
$\widehat F(\xi/(2\pi))=\widehat g(\xi/(2\pi)) M(\xi)$, with
\[
 M=\begin{pmatrix}x&b\\ b&y\end{pmatrix},\qquad
 x=e^{a\xi-a^2/2},\qquad y=e^{-a\xi-a^2/2}.
\]
We reuse $x$ as a matrix entry from now on.
The matrix $M$ is positive definite when $b^2<e^{-a^2}$.
Let $\mathbb E$ denote expectation under $N(0,1/q)$, the
probability measure proportional to $|\widehat g(\xi/(2\pi))|^q d\xi$.
Define
\[
        L(a,b)=\frac{\|\widehat F\|_{S_p^2[L^q]}}
                          {2^{1/p}\|\widehat g\|_q}.
\]
We claim that
\begin{equation}\label{eq:scalarmin}
 L(a,b)=\min_{h\in\R}
 \cosh(2rh)^{1/r}
 \left(\mathbb E\,\frac12
       \Tr\left[(e^{-hJ} M e^{-hJ})^q\right]\right)^{1/q}.
\end{equation}

To see this, normalize the factors in \eqref{eq:cross}
by $\|A\|_{2r}=\|B\|_{2r}=1$. There is a minimizing pair as
above. We show that $S=AA^*$ and $T=B^*B$ are unique.
For two minimizing pairs with indices $0,1$ put
\[
 e^H=S_0^{-1/2} S_1 S_0^{-1/2},\qquad
 e^K=T_0^{-1/2} T_1 T_0^{-1/2},
 \quad H=H^*,\quad K=K^*.
\]
On the strip $0\le\Re z\le1$, apply the three-lines theorem in
$L^q(S_q^2)$ to
\[
 e^{-zH/2} S_0^{-1/2} \widehat F\, T_0^{-1/2}e^{-zK/2}.
\]
Both boundary norms equal the minimum by polar decomposition.
At the midpoint the corresponding left square is
$S_{1/2}=S_0^{1/2}e^{H/2}S_0^{1/2}\le(S_0+S_1)/2$.
Its Schatten $r$-norm is at most one, strictly less if
$S_0\ne S_1$ by strict convexity. The right square has the same
property. A strict decrease would contradict \eqref{eq:cross}.
By adjunction $S=T$, and by reflection of frequency and
conjugation by $J$ one has $JSJ=S$. Thus the positive outside
factors agree and are scalar multiples of $e^{hJ}$ for some real
$h$. Substitution in \eqref{eq:cross} proves \eqref{eq:scalarmin}.

\subsection{The mixed fourth-order term}

Let $\Phi(a,b,h)$ be the expression minimized in
\eqref{eq:scalarmin}. It is smooth near the origin. On a small
closed parameter box the matrix and its inverse and all their
derivatives of any fixed order are bounded by $C e^{C|\xi|}$.
The same holds after taking the power $q$, for example by the
divided-difference formulas for a matrix function on the positive
axis. These bounds permit differentiation under Gaussian integration.

At $b=0$ the minimizing $h$ is zero by symmetry and uniqueness,
so $L(a,0)=1$. Write
\[
 d=\frac{x^{q-1}-y^{q-1}}{x-y},\qquad
 e=\frac{x^{q-1}+y^{q-1}}{x+y},\qquad u=x+y,
\]
with continuous values on the diagonal. The quadratic expansion
at $b=h=0$, holding $a$ fixed, is
\begin{align}
 \Phi(a,b,h)
    &=1+\frac12\bigl(D b^2-2A b h+C h^2\bigr)
               +O((|b|+|h|)^3),\label{eq:second}\\
 D&=\mathbb E d,\qquad A=\mathbb E[(d+e)u],
       \qquad C=4r+\mathbb E[(d+e)u^2].\nonumber
\end{align}
Indeed, writing $M_0=\operatorname{diag}(x,y)$, the matrix inside
the power is
\[
 M_0+(b-hu)J+(h^2u-2bh)I+O_\xi((|b|+|h|)^3).
\]
For $\Tr M^q/q$ the second derivative along $J$ at $M_0$ is
$2d$, and the first derivative along $I$ is $eu$.
The factor involving $\cosh$ contributes $2rh^2$.

As $C>0$, the implicit function theorem gives a smooth minimizing
$h$ near zero. Indeed, the global minimizers converge to zero
as $(a,b)\to(0,0)$ by compactness of the normalized outside factors,
the invertibility argument above and uniqueness. Hence
\[
              L_{bb}(a,0)=D-A^2/C .
\]
With $s=a^2$, expansion of the three expectations gives
\begin{align*}
 D&=(q-1)-\frac{(q-1)(q-2)}{3}s+O(s^2),\\
 A&=2q-\frac{(q-1)(2q-1)}{3}s+O(s^2),\\
 C&=4(r+q)-\frac{4(q-1)(q+1)}{3}s+O(s^2).
\end{align*}
Indeed, with $v=a\xi$ we have
\[
 d=e^{-(q-2)s/2}\frac{\sinh((q-1)v)}{\sinh v},\qquad
 e=e^{-(q-2)s/2}\frac{\cosh((q-1)v)}{\cosh v},\qquad
 u=2e^{-s/2}\cosh v .
\]
Taking the terms through degree two in $a$ and using
$\mathbb E\xi^2=1/q$ gives these coefficients. Substitution of
$r=q/(q-2)$ now yields
\[
                 L_{bb}(a,0)=p-1+\frac{2(2-p)}3 a^2+O(a^4).
\]

The function $L$ is even in each variable, by frequency reflection
and conjugation by $\operatorname{diag}(1,-1)$. Also
$L(0,b)=\alpha_b^{1/p}$ by the elementary tensor norm in
\eqref{eq:pisier}, or directly by minimizing \eqref{eq:scalarmin}
at $a=0$. Since $(\alpha_b^{1/p})''|_{b=0}=p-1$, the two axis
identities and Taylor's formula yield
\[
 \frac{\|\widehat F_{t,t}\|_{S_p^2[L^q]}}
        {B_p\|F_{t,t}\|_{L^p(S_p^2)}}
       =\frac{L(t,t)}{\alpha_t^{1/p}}
       =1+\frac{2-p}{3}t^4+O_p(t^6).
\]
Here $\|\widehat g\|_q=B_p\|g\|_p$.
This proves \eqref{eq:two} by \eqref{eq:bridge}.
In higher dimension tensor with scalar Gaussians in the other
coordinates. Multiplication by a fixed scalar function in a new
variable multiplies the matrix $L^s$ norm by its $L^s$ norm,
by \eqref{eq:matrixsup}.
Approximation by compactly supported tests preserves strictness
by continuity. Dilation then gives the local assertion.

\subsection{An explicit two-by-two example}

At $p=4/3$ the preceding test yields the concrete bound
\begin{equation}\label{eq:concrete}
       H_{4/3,2}(\R)>\frac{421}{400}B_{4/3}>0.985 .
\end{equation}
Take $b=62/63$ and $a>0$ such that $c=e^{-a^2/8}=10/11$.
In this case $M$ is invertible with negative determinant
$v=c^8-b^2$. Formula \eqref{eq:scalarmin} remains valid because
$q=4$ is even. The argument for the minimizing factors uses only
invertibility, adjunction and reflection, and $F$ is still
invertible since $b<1$.

Write $t=\tanh(2h)$ and $U=c^4\cosh(a\xi)$, with
$\xi\sim N(0,1/4)$. The determinant of $e^{-hJ} M e^{-hJ}$
is $v$ and half its trace is $(U-bt)/\sqrt{1-t^2}$.
For half-trace $w$ and determinant $v$, half the trace of the fourth
power is $8w^4-8vw^2+v^2$. Since
$\alpha_b^3=313^3/63^4$, \eqref{eq:bridge} and
\eqref{eq:scalarmin} reduce the first inequality of
\eqref{eq:concrete} to positivity on $[-1,1]$ of
\begin{align*}
 P(t)={}&(1+t^2)^2\big[8\mathbb E(U-bt)^4
        -8v(1-t^2)\mathbb E(U-bt)^2+v^2(1-t^2)^2\big]\\
 &{}-\frac{313^3}{63^4}\left(\frac{421}{400}\right)^4(1-t^2)^4 .
\end{align*}
All coefficients are rational, since
$\mathbb E U^k=2^{-k}\sum_{j=0}^k\binom{k}{j}c^{4k-(k-2j)^2}$.
For $(l,r)=(-1,9/20)$ and $(9/20,1)$ expand
\[
             (1+z)^8 P\left(\frac{l+r z}{1+z}\right).
\]
For each $j=0,\ldots,8$ the coefficient of $z^j$ is greater than
$\binom8j/3000$ in both expansions, by the binomial theorem.
This proves positivity on both intervals. The accompanying
\texttt{two.py} verifies these eighteen inequalities in rational
arithmetic.

\section{A strict upper bound at every finite level}\label{sec:finite}

The approach to one requires unbounded matrix size. The issue is
uniformity over all matrix functions of a given size, even when
their singular values spread over many scales.

\begin{theorem}\label{thm:finite}
For every $d\ge1$ there exists $C_d<\infty$ such that, for
$1<p<2$, $q=p/(p-1)$ and all $n\ge1$,
\[
 H_{p,n}(\R^d)\le 1-\sin(2\pi/q)\exp(-C_d n^2).
\]
\end{theorem}

We use the following form of the Nazarov--Jaming uncertainty
principle \cite[Main Theorem]{Jaming}. For measurable $E,D\subset\R^d$ of finite
measure and $f\in L^2(\R^d)$ supported on $E$,
\begin{equation}\label{eq:uncertainty}
       \|f\|_2^2\le C(d)e^{C(d)|E||D|}
                   \int_{\R^d\setminus D}|\widehat f|^2 .
\end{equation}
We will extract two such sets of measure product $O(n^2)$ by
averaging along the two edges of an interpolation strip. On the
first edge an average locates an entry with substantial mass
in a bounded interval of logarithmic singular values. On the
second edge a shift of the averaging kernel by one imaginary unit
picks out exactly the same entry and an output at the reciprocal
scale. The shift is needed because singular values occur to
different powers at the two edges.

\subsection{The two boundary estimates}

Put $\theta=2/q$ and $1/r=1-\theta$. Take $k=\lceil K_d n^2\rceil$
with $K_d\ge1$ to be chosen. Suppose that
\[
 H_{p,n}(\R^d)>1-\epsilon,\qquad
             \epsilon=\sin(\pi\theta)e^{-50k}.
\]
By \eqref{eq:matrixsup} we may choose matrix functions $F$ with
\begin{equation}\label{eq:nearsp}
        \|F\|_{L^p(S_p^n)}=1,\qquad
        \|\widehat F\|_{S_p^n[L^q]}>1-\epsilon.
\end{equation}
Indeed, start with a unit matrix test $X$ and multiply $\widehat X$
on the left and right by matrices of Schatten $2p$-norm one that
nearly realize the supremum in \eqref{eq:matrixsup} for the
operator space $L^q$, using $S_p^n[L^q]$ there. The same products with
$X$ have $L^p(S_p^n)$ norm at most one. We may take $X$ simple with finite-measure support by density,
then normalize the product to obtain $F$.

Write a singular value decomposition
\[
        F(x)=\sum_a s_a(x)^{1/p} U_a(x),\qquad
        U_a=u_a v_a^*,\quad s_a>0,
\]
omitting zero singular values. Thus $\int\sum_a s_a=1$. Put
\[
 A=\int\sum_a s_a u_a u_a^*,\qquad
 B=\int\sum_a s_a v_a v_a^*,\qquad
 F_z=\sum_a s_a^{1-z/2}U_a .
\]
Use fixed left and right bases in which $A,B$ are diagonal with
entries $\alpha_i,\beta_j$ respectively. All matrix powers act
on the respective supports, with value zero on the kernels.
In fact $F_z$ takes values between these supports almost everywhere.
Write
\[
             Y_z=A^{(z-1)/2}\widehat{F_z} B^{(z-1)/2}.
\]
Since $\widehat F=A^{1/(2r)}Y_\theta B^{1/(2r)}$, the two outside
factors have Schatten $2r$-norm one. By \eqref{eq:cross} and
\eqref{eq:nearsp}, $\|Y_\theta\|_{L^q(S_q^n)}>1-\epsilon$.

Choose a simple dual test $G=\sum_b t_b^{1/p} V_b$, in the same
singular value notation, with finite-measure support,
$\int\sum_b t_b=1$ and $\Re\Phi(\theta)>1-\epsilon$, where
\[
  G_z=\sum_b t_b^{1-z/2}V_b,\qquad
  \Phi(z)=\int\Tr\bigl[G_{\bar z}(\xi)^*Y_z(\xi)\bigr]\,d\xi .
\]
The scalar function is bounded and analytic on the open strip
$0<\Re z<1$ and continuous on its closure, by simplicity of the
data. For every real $\tau$,
\begin{equation}\label{eq:finiteedges}
  \|Y_{i\tau}\|_{L^\infty(S_\infty^n)}\le1,\qquad
  \|Y_{1+i\tau}\|_{L^2(S_2^n)}=1 .
\end{equation}
For the first assertion test on vectors and apply Cauchy--Schwarz
in $(x,a)$ with weights $s_a(x)$. The two square integrals are
bounded by the squared vector norms by the definitions of $A,B$.
The second assertion is Plancherel. The corresponding dual norms
of $G_{\bar z}$ equal one, so $|\Phi|\le1$ by the three-lines theorem.

The harmonic measures at $\theta$ on the two edges of the strip
have densities
\[
       \frac{\sin(\pi\theta)}
       {2(\cosh(\pi\tau)\mp\cos(\pi\theta))}.
\]
Each is at least $\tfrac14\sin(\pi\theta)e^{-8\pi k}$ on
$[-8k,8k]$. The Poisson formula for $1-\Re\Phi$ therefore gives
\begin{equation}\label{eq:averagevertical}
  \int_{-8k}^{8k}(1-\Re\Phi(j+i\tau))\,d\tau
        \le 4e^{-20k}\qquad (j=0,1).
\end{equation}
In particular, writing $\|\cdot\|_2$ for the $L^2(S_2^n)$ norm,
\begin{equation}\label{eq:nearunitary}
   \int_{-8k}^{8k}
    \|Y_{1+i\tau}-G_{1-i\tau}\|_2^2\,d\tau\le8e^{-20k}.
\end{equation}

\subsection{Averaging on a logarithmic interval}

Define an entire function $\rho$ by
\[
 \rho(z)=c_k\left(\frac{\sin(z/(2k))}{z/(2k)}\right)^{2k},
 \qquad \int_\R\rho(\tau)\,d\tau=1 .
\]
The constants $c_k$ are bounded, by integrating on $[-1,1]$.
For $-1\le y\le0$ we have
\[
   |\rho(\tau+iy)|\le C\min\{1,(2k/|\tau|)^{2k}\},\qquad
   \int_{|\tau|>8k}|\rho(\tau+iy)|\,d\tau\le C e^{-2k}.
\]
Indeed $|\sin w|\le e^{|\Im w|}\min(1,|w|)$.
The function
\[
       \chi(v)=\int_\R\rho(\tau)e^{-i\tau v/2}\,d\tau
\]
vanishes off $[-2,2]$, by writing the sinc factor as an
average of characters on an interval and taking $2k$ convolutions.
Contour translation gives the second identity we need,
\begin{equation}\label{eq:shift}
  \int_\R\rho(\tau-i)e^{-i\tau v/2}\,d\tau=e^{v/2}\chi(v).
\end{equation}
Here and below $C$ denotes absolute constants which may vary.

By \eqref{eq:averagevertical},
$\Re\int\rho(\tau)\Phi(i\tau)\,d\tau\ge1-Ce^{-2k}$.
We first discard the rows with $\alpha_i<1/(64n)$ and columns
with $\beta_j<1/(64n)$. Let $P_0,Q_0$ project onto these two
coordinate sets. Then $\|P_0Y_{1+i\tau}\|_2\le1/8$ and
$\|Y_{1+i\tau}Q_0\|_2\le1/8$, by Plancherel and the definitions
of $A,B$. The corresponding norms of $G_{1-i\tau}$ are independent
of $\tau$ by singular vector orthogonality. By
\eqref{eq:nearunitary} each is at most $1/8+Ce^{-10k}$.
Writing $V_b=u'_b(v'_b)^*$ gives, for every $\tau$,
\[
 \|P_0 G_{-i\tau}\|_{L^1(S_1^n)}
 \le \int\sum_b t_b\|P_0u'_b\|
 \le\left(\int\sum_b t_b\|P_0u'_b\|^2\right)^{1/2}
 =\|P_0G_{1-i\tau}\|_2 .
\]
The column estimate is identical. Hence by \eqref{eq:finiteedges},
replacing $G_{-i\tau}$ by $(I-P_0)G_{-i\tau}(I-Q_0)$ in the
left edge pairing costs at most $1/4+Ce^{-10k}$.

For large enough $K_d$, some retained entry $(i,j)$ thus contributes
at least $1/(2n^2)$ in modulus to the averaged pairing.
Fix this entry, put $a_0=\alpha_i\beta_j\ge(64n)^{-2}$, and write
\[
  L_M(x)=\sum_a s_a(x)\chi\bigl(\log(s_a(x)/M)\bigr)(U_a(x))_{ij}.
\]
Expanding both singular value decompositions, the contribution is
\begin{equation}\label{eq:bandpair}
     a_0^{-1/2}\int \sum_b t_b(\xi)\overline{(V_b(\xi))_{ij}}\,
       \widehat{L_{a_0/t_b(\xi)}}(\xi)\,d\xi .
\end{equation}
Indeed the oscillation in $\tau$ is
$\exp(-i\tau\log(s_a t_b/a_0)/2)$.
Since $\int\sum_b t_b=1$, some $M>0$ satisfies
\[
            \|L_M\|_1\ge \frac{\sqrt{a_0}}{3n^2}
                          \ge\frac{1}{192n^3}.
\]
For $f=M^{-1/2}L_M$, the set $E=\{x:f(x)\ne0\}$ lies where at least one
$s_a\ge Me^{-2}$. Hence
\begin{equation}\label{eq:massone}
        |E|\le e^2/M,\qquad
        \|f\|_2\ge\frac{1}{192 e n^3}.
\end{equation}

\subsection{The reciprocal interval on the Fourier side}

Take the $(i,j)$ entry of $Y_{1+i\tau}-G_{1-i\tau}$, multiply
by $(M/a_0)^{i\tau/2}\rho(\tau-i)$ and integrate in $\tau$.
The resulting $L^2$ norm is at most $Ce^{-2k}$. On $[-8k,8k]$
this follows by Cauchy--Schwarz from \eqref{eq:nearunitary}
and the uniform bound on the kernel. On the complement use the
tail bound and the two unit norms.

The first term is exactly $\widehat f$. Indeed, the matrix
powers in $Y_{1+i\tau}$ cancel $a_0^{-i\tau/2}$ and by
\eqref{eq:shift} each input coefficient becomes
\[
    s_a^{1/2}\exp\bigl(\tfrac12\log(s_a/M)\bigr)
        \chi\bigl(\log(s_a/M)\bigr)
       =M^{-1/2}s_a\chi\bigl(\log(s_a/M)\bigr).
\]
In the second term the corresponding logarithm is
$\log(a_0/(Mt_b))$. Thus this term vanishes outside the set $D$
where at least one $t_b\ge e^{-2}a_0/M$. In particular
\[
      |D|\le e^2 M/a_0,\qquad
      \|\mathbf1_{\R^d\setminus D}\widehat f\|_2\le Ce^{-2k}.
\]
Both averages are legitimate $L^2$ integrals by the kernel bounds
and Plancherel. We have $|E||D|\le e^4(64n)^2$.
Combining \eqref{eq:uncertainty} with \eqref{eq:massone} gives
\[
       (192 e n^3)^{-2}\le C(d)\exp(C(d)n^2-4k).
\]
This is impossible for $k=\lceil K_d n^2\rceil$ with $K_d$
sufficiently large depending only on $d$. Taking
$C_d=50(K_d+1)$ proves Theorem~\ref{thm:finite}.

\subsection{Growth in the dimension}

The other upper bound in Theorem~\ref{thm:main} follows from the
scalar inequality. For $1<p<2$ and $1/r=2/p-1$, taking the two
outside factors equal to $I_n$ in \eqref{eq:cross} gives
\begin{align*}
 \|\widehat F\|_{S_p^n[L^q]}
 &\le n^{1/r}\|\widehat F\|_{L^q(S_q^n)}
  \le n^{1/r}\left(\sum_{i,j}\|\widehat F_{ij}\|_q^2\right)^{1/2}\\
 &\le n^{1/r}B_p^d\left(\sum_{i,j}\|F_{ij}\|_p^2\right)^{1/2}
  \le n^{1/r} B_p^d\|F\|_{L^p(S_p^n)} .
\end{align*}
The second and fourth bounds use Minkowski's inequality and
comparison with the Hilbert--Schmidt norm, since $p<2<q$.
By \eqref{eq:matrixsup}, applied to $\widehat X$ with
$E=L^q$ and $s=p$, we may use this estimate with $F=A X B$
and take the supremum over both factors. Thus
$H_{p,n}(\R^d)\le n^{2/p-1}B_p^d$.
In particular, for any sequence with $\log n(d)=o(d)$,
\[
               \lim_{d\to\infty} H_{p,n(d)}(\R^d)^{1/d}=B_p .
\]
The scalar lower bound gives one direction, and the two endpoints
follow directly from the scalar and complete norms.

\section*{Acknowledgment}

I asked for a new problem of substantial mathematical interest
and encouraged transferring ideas across topics.
Astra, an AI assistant from OpenAI, selected Pisier's question,
developed the compressed translation tests, the perturbation of
a matrix Gaussian and the finite-level upper bound, checked
the estimates and drafted the paper.

\end{document}